\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\eps}{\varepsilon}
\newcommand{\gmax}{\bar g}
\newcommand{\numax}{\bar\nu}
\newcommand{\numin}{\nu_{\min}}
\newcommand{\cmin}{c_{\min}}
\newcommand{\inn}{\delta^-}
\newcommand{\out}{\delta^+}
\newcommand{\CC}{\mathcal{C}}

\title{Bounded Queues in Instantaneous Dynamic Equilibria\\ under Constant Inflow}
\hypersetup{pdftitle={Bounded Queues in Instantaneous Dynamic Equilibria under Constant Inflow},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In an instantaneous dynamic equilibrium (IDE) every particle of a flow over time follows a path that is shortest with respect to the queues it sees now, and it may change its route at every node. We study such flows with point queues, one sink and a constant inflow that lasts for ever, starting from the empty network. IDE flows need not settle to a steady state, and it was left open whether their queues stay bounded when the inflow is at most the capacity $\kappa$ of a minimum cut. We show that they do whenever the inflow is strictly below $\kappa$: on every network, with cycles and several sources allowed, one constant bounds the total flow volume in all IDE flows at all times. When the inflow equals $\kappa$, the volume grows sublinearly on every network, so the sink receives the full inflow rate in the long run. For this critical inflow we also prove bounded volume on networks of internally disjoint paths, with an explicit constant, and on all networks built from such paths and from arbitrary networks with a larger minimum cut by series composition and by fans, where groups of parallel paths merge and continue through further networks of this kind. The results for general networks use a fluid limit in which the transit times vanish, and the exact rate at which the volume of that limit decreases. The results for paths use a direct argument at times of almost maximal volume. Whether the volume stays bounded at the critical inflow on every network remains open.
\end{abstract}

\section{Introduction}

Drivers with a navigation device, and packets in a network whose routers measure the current delays, choose their routes by the state of the network at the moment of the decision. Instantaneous dynamic equilibria model this behaviour for flows over time. They were introduced for the deterministic queue model in~\cite{ghs}: each edge has a transit time and a capacity, particles that arrive faster than the capacity wait in a queue at the tail of the edge, and a flow is an \emph{instantaneous dynamic equilibrium} (IDE) if flow enters an edge only while the edge lies on a shortest path to the sink, where the length of an edge is its transit time plus its current waiting time. A particle does not anticipate how the queues will change while it travels. This is the difference to a dynamic equilibrium (Nash flow over time), in which every particle knows the future queues on its path.

In~\cite{ghs} the existence of IDE flows is proved, and it is shown that on networks with one sink every IDE flow empties the network in finite time once the inflow has stopped, while with two sinks an IDE flow may travel in cycles for ever. In the present paper the inflow never stops. The existence results of~\cite{ghs} include this case, but the long-run behaviour of the flows is not discussed there. The natural question is then whether the queues stay bounded. If the inflow rate $u$ of a single source exceeds the capacity $\kappa$ of a minimum cut between source and sink, every flow has unbounded volume (Remark~\ref{rem:above}). For dynamic equilibria it is known that queues stay bounded and that a steady state is reached in finite time if $u\le\kappa$~\cite{cco}. IDE flows behave differently: in~\cite{gh} a network with $u=\kappa$ is given on which the IDE flow never becomes periodic, and its queues grow in every cycle while they stay below a constant. Whether the queues of IDE flows stay bounded on every network with $u\le\kappa$ is left open in~\cite[Section~5]{gh}, where it is noted that boundedness seems intuitive, and that the growing queues of this example leave room for doubt.

\subsection{Results}

The model is defined in Section~\ref{sec:model}. All flows start from the empty network, and all networks have one sink $t$. The \emph{volume} $V(\theta)$ is the amount of flow in the network at time $\theta$, in queues or on the way along edges. It differs from the total length of all queues by at most $\sum_e\nu_e\tau_e$, where $\nu_e$ is the capacity and $\tau_e$ the transit time of edge $e$, so the volume is bounded if and only if all queues are. We first state the results for one source $s$ with constant inflow rate $u$ and minimum $s$-$t$ cut capacity $\kappa$.

\begin{theorem}[inflow below the minimum cut]\label{thm:below}
On every network with $u<\kappa$ there is a constant $B$, which depends only on the network and on $u$, such that every IDE flow satisfies $V(\theta)\le B$ for all $\theta\ge0$.
\end{theorem}

\begin{theorem}[inflow equal to the minimum cut]\label{thm:sub}
On every network with $u\le\kappa$ every IDE flow satisfies $V(\theta)/\theta\to0$ as $\theta\to\infty$. So the volume that has reached the sink by time $\theta$, divided by $\theta$, tends to $u$.
\end{theorem}

Both theorems hold for several sources under the corresponding cut condition, and for inflow rates that vary in time within a bounded distance of a constant rate; the precise statement is Theorem~\ref{thm:general}.

For $u=\kappa$ we obtain bounded volume on the following networks.

\begin{theorem}[disjoint paths]\label{thm:paths}
Let the network consist of $m$ internally disjoint $s$-$t$ paths, and let $u\le\kappa$. Every IDE flow satisfies $V(\theta)\le B$ for all $\theta\ge0$, where $B$ is the explicit constant~\eqref{eq:B} with $\Lambda=C=0$ and $\gmax=u$. If $u=\kappa$, then $V$ is moreover non-decreasing and hence converges.
\end{theorem}

The network from~\cite[Theorem~4.5]{gh} mentioned above is of this kind, with two paths, and \eqref{eq:B} gives $B=202$ for it. In an exact computation of this flow up to time $60$ the volume stays below $8$ (Section~\ref{sec:example}).

\begin{theorem}[compositions]\label{thm:comp}
Let $u=\kappa$, and let the network belong to the class $\CC$ of Definition~\ref{def:class} at rate $\kappa$. This class contains the networks of internally disjoint paths and all networks with a larger minimum cut, and it is closed under series composition and under fans, in which internally disjoint paths from the source merge in groups and each group is followed by a network of the class. Then there is a constant that bounds the volume of every IDE flow at all times.
\end{theorem}

To our knowledge these are the first general bounds on the queues of IDE flows under inflow that lasts for ever. The bound in Theorem~\ref{thm:below} comes from a compactness argument and is not explicit. Bounded queues do not mean that the flow settles: in Section~\ref{sec:example} we give an IDE flow with $u=\frac34\kappa$ that is periodic and never reaches a steady state.

\subsection{Overview of the proofs}\label{sec:overview}

\paragraph{General networks.}
Suppose that the volume of IDE flows were unbounded. Take a large number $M$, look at the first time at which the volume reaches $M$, and measure both time and volume in units of $M$. All rates are bounded, so for $M\to\infty$ a subsequence of the rescaled flows converges. In the limit the transit times have disappeared, and what remains is a \emph{fluid IDE}: queues that are served at full capacity, flow conservation, and no flow into an edge that is strictly longer than a shortest path (Lemma~\ref{lem:limit}). The last property survives the limit because being strictly longer is an open condition.

In a fluid IDE let $Z$ be the set of nodes with distance $0$ to the sink, that is, the nodes with a path to $t$ that carries no queue. An edge that enters $Z$ from outside must hold a queue, since otherwise its tail would belong to $Z$. So it delivers flow into $Z$ at its full capacity. Conversely, no flow is sent from a node of $Z$ into an edge that leaves $Z$ or holds a queue. Hence all flow that enters $Z$ goes on to the sink without delay, and the rate into the sink is at least the capacity of the cut around $Z$, plus the inflow inside $Z$. If the cut has more capacity than the inflow outside $Z$, the volume decreases at a fixed rate (Lemma~\ref{lem:drift}). This contradicts the choice of the time at which the volume reached $M$ for the first time. With inflow equal to the capacity of a minimum cut, the same computation shows that the fluid volume does not increase, which gives Theorem~\ref{thm:sub}.

\paragraph{Disjoint paths at the critical inflow.}
For $u=\kappa$ the fluid limit only says that the volume does not increase at the large scale, and the transit times matter. Here we use two facts. The volume grows only while some path delivers less than the capacity of its narrowest edge, and a path that does so holds only a bounded volume at that time (Lemma~\ref{lem:idle}). So at a time $b$ of almost maximal volume some path $j$ holds little flow. Consider the paths that hold a lot of flow at time $b$, and the last moment $\tau$ at which one of them was chosen. Since $\tau$ these paths have delivered flow at their full rates, so they held much more flow at $\tau$ than at $b$ if $b-\tau$ were large, and then the total volume at $\tau$ would have exceeded the maximum. So $b-\tau$ is bounded. The path chosen at $\tau$ was then no longer than path $j$, whose waiting time was small at that time as well. So the chosen path did not hold a lot of flow after all. Repeating this at most $m-1$ times bounds the volume of every path.

\paragraph{Compositions.}
The argument for paths works for inflows that may pause, as long as the inflow during any interval exceeds $\kappa$ times its length by at most a constant. It also tolerates bounded changes of the remaining distance at the ends of the paths. The flow that leaves a network with bounded volume has such a form, and this allows an induction along series compositions and fans.

\subsection{Scope}

The theorems hold for every IDE flow, not for a particular one; IDE flows are not unique in general~\cite{ghs}. All transit times are positive, as in~\cite{ghs}, and we make no claim for zero transit times. With several sinks volume may remain in the network for ever even after the inflow has stopped~\cite{ghs}, and we treat one sink only. Theorem~\ref{thm:comp} does not cover all networks; the remaining cases at $u=\kappa$ are discussed in Section~\ref{sec:open}. One step of the proof for general networks, the computation of the rate into the sink, is checked in Lean~4 (Section~\ref{sec:lean}); all other steps are proved on paper.

\section{Model}\label{sec:model}

\paragraph{Flows.}
We use the model of~\cite{ghs}. The network is a finite directed graph $G=(N,E)$, possibly with parallel edges, with a sink $t\in N$. Each edge $e$ has a transit time $\tau_e>0$ and a capacity $\nu_e>0$. Let $\inn(v)$ and $\out(v)$ be the sets of edges that enter and leave $v$, and for $Z\subseteq N$ let $\inn(Z)$ be the set of edges from $N\setminus Z$ to $Z$. For a set $S$ of edges, $\nu(S)=\sum_{e\in S}\nu_e$. At each node $v\ne t$ flow enters the network at a measurable rate $g_v(\theta)\ge0$, $\theta\ge0$, with bounded total $\sum_vg_v$.

A flow over time consists of inflow rates $f^+_e$ and outflow rates $f^-_e$, $e\in E$, which are non-negative, measurable and locally integrable functions on $[0,\infty)$ with $f^-_e=0$ on $[0,\tau_e)$. Let $F^+_e(\theta)=\int_0^\theta f^+_e$ and $F^-_e(\theta)=\int_0^\theta f^-_e$. The queue of $e$ at time $\theta$ is
\begin{equation}\label{eq:queue}
q_e(\theta)=F^+_e(\theta)-F^-_e(\theta+\tau_e).
\end{equation}
The flow is \emph{feasible} if for almost every $\theta\ge0$
\begin{align}
\sum_{e\in\out(v)}f^+_e(\theta)-\sum_{e\in\inn(v)}f^-_e(\theta)&=g_v(\theta)\qquad\text{for all }v\in N\setminus\{t\},\label{eq:cons}\\
f^-_e(\theta+\tau_e)&=\begin{cases}\nu_e&\text{if }q_e(\theta)>0,\\ \min\{f^+_e(\theta),\nu_e\}&\text{otherwise}\end{cases}\qquad\text{for all }e\in E.\label{eq:cap}
\end{align}
So the flow starts with an empty network at time $0$. By~\eqref{eq:cap}, $q_e$ is absolutely continuous with $q_e'=f_e^+-\nu_e$ where $q_e>0$ and $q_e'=\max\{f^+_e-\nu_e,0\}$ elsewhere, almost everywhere. As $q_e(0)=0$, we get $q_e\ge0$ at all times. Flow that joins the queue at its end at time $\theta$ leaves the edge at time $\theta+\tau_e+q_e(\theta)/\nu_e$.

\paragraph{Equilibrium.}
The current travel time of $e$ is $c_e(\theta)=\tau_e+q_e(\theta)/\nu_e$. The label $\ell_v(\theta)$ is the length of a shortest $v$-$t$ path with respect to the edge lengths $c_e(\theta)$. So $\ell_t=0$, and $\ell_v=\min_{e=vw}(c_e+\ell_w)$ for $v\ne t$. An edge $e=vw$ is \emph{active} at time $\theta$ if $\ell_v(\theta)=c_e(\theta)+\ell_w(\theta)$. A feasible flow is an \emph{instantaneous dynamic equilibrium} (IDE) if for almost every $\theta$ and every edge $e$
\begin{equation}\label{eq:ide}
f^+_e(\theta)>0\quad\Longrightarrow\quad e\text{ is active at time }\theta.
\end{equation}

An edge that leaves $t$ is never active, since $c_e>0$. Let $N'$ be the set of nodes from which $t$ can be reached. We assume that $g_v=0$ for $v\notin N'$. An edge from $N'$ to $N\setminus N'$ has an infinite label at its head and is not active, so no flow ever enters $N\setminus N'$. We therefore delete these nodes and assume from now on that \emph{$t$ can be reached from every node}. This does not change any cut capacity between a source and $t$. All labels are then finite, and they are continuous functions of time, as minima of finitely many continuous path lengths.

\paragraph{Comparison with~\cite{ghs}.}
The definitions are those of~\cite[Section~2]{ghs}, specialized to one sink. There, every commodity has its own source, and for a common sink only the aggregated flow matters, which is the flow considered here; several sources are allowed. At the sink~\cite{ghs} asks that the net rate into $t$ is non-negative, which holds for IDE flows because nothing enters the edges that leave $t$. Conditions~\eqref{eq:cons}, \eqref{eq:cap} and~\eqref{eq:ide} are stated in~\cite{ghs} for all $\theta$. We ask for them almost everywhere, so our class of flows contains that of~\cite{ghs}. An IDE flow exists for constant and, more generally, right-constant inflow rates~\cite[Theorem~3.4]{ghs}, and for bounded measurable inflow rates~\cite[Theorem~5.8]{ghs}. In~\cite{ghs} the inflow rate may vary with time; here it is constant in Theorems~\ref{thm:below} to~\ref{thm:comp}, and it varies within the limits of the next paragraph in the proofs.

\paragraph{Volume.}
The volume in the network is
\[
V(\theta)=\sum_{e\in E}\big(F^+_e(\theta)-F^-_e(\theta)\big)=\sum_eq_e(\theta)+\sum_e\big(F^-_e(\theta+\tau_e)-F^-_e(\theta)\big).
\]
By~\eqref{eq:cap} we have $f^-_e\le\nu_e$, so
\begin{equation}\label{eq:Vq}
\sum_eq_e\ \le\ V\ \le\ \sum_eq_e+\sum_e\nu_e\tau_e .
\end{equation}
Summing~\eqref{eq:cons} over $v\ne t$ shows that $V(\theta)$ is the total inflow up to time $\theta$ minus the volume that has reached $t$. So $V$ is absolutely continuous, and $V'\le\sum_vg_v$ almost everywhere.

\paragraph{Inflow with a window bound.}
Let $u=(u_v)_{v\ne t}$ be non-negative numbers and $\gmax,C\ge0$. We say that the inflow is of \emph{type $(u,\gmax,C)$} if $\sum_vg_v\le\gmax$ at all times and
\begin{equation}\label{eq:window}
\int_a^bg_v(\theta)\,d\theta\ \le\ u_v\,(b-a)+C\qquad\text{for all }v\ne t\text{ and }0\le a\le b .
\end{equation}
The constant inflow with rates $u_v$ is of type $(u,\sum_vu_v,0)$. Note that~\eqref{eq:window} bounds the inflow from above only, so the inflow may pause for arbitrarily long.

\paragraph{Cut conditions.}
For $W\subseteq N\setminus\{t\}$ let $u(W)=\sum_{v\in W}u_v$. The \emph{weak cut condition} is
\[
\nu(\inn(Z))\ \ge\ u(N\setminus Z)\qquad\text{for all }Z\subseteq N\text{ with }t\in Z .
\]
The \emph{strict cut condition} is $\gamma>0$, where
\begin{equation}\label{eq:gamma}
\gamma=\min\big\{\nu(\inn(Z))-u(N\setminus Z)\ :\ t\in Z\subseteq N,\ u(N\setminus Z)>0\big\},
\end{equation}
and $\gamma=\infty$ if $u=0$. For a single source $s$ with rate $u>0$ the sets $Z$ in~\eqref{eq:gamma} are those with $t\in Z$ and $s\notin Z$. So the weak condition is $u\le\kappa$, the strict one is $u<\kappa$, and $\gamma=\kappa-u$.

\begin{remark}[inflow above the minimum cut]\label{rem:above}
Let $u>\kappa$ for a single source, and let $Z$ be a minimum cut, with $t\in Z$ and $s\notin Z$. We integrate~\eqref{eq:cons} up to time $\theta$ and sum over $v\notin Z$. The volume on the edges with tail outside $Z$ is then $u\theta$ plus the flow that has returned over edges from $Z$ to $N\setminus Z$, minus $\sum_{e\in\inn(Z)}F^-_e(\theta)$. So $V(\theta)\ge u\theta-\kappa\theta$ for every feasible flow, and no routing keeps the volume bounded.
\end{remark}

We shall prove the following common generalization of Theorems~\ref{thm:below} and~\ref{thm:sub}.

\begin{theorem}\label{thm:general}
Let a network with one sink, numbers $u=(u_v)_{v\ne t}$ and $\gmax,C\ge0$ be given.
\begin{enumerate}
\item[(a)] Under the strict cut condition there is a constant $B$, which depends only on the network, $u$, $\gmax$ and $C$, such that $V(\theta)\le B$ for all $\theta\ge0$ and every IDE flow with inflow of type $(u,\gmax,C)$.
\item[(b)] Under the weak cut condition there is for every $\eps>0$ a time $\theta_\eps$, which depends only on the network, $u$, $\gmax$, $C$ and $\eps$, such that $V(\theta)\le\eps\theta$ for all $\theta\ge\theta_\eps$ and every IDE flow with inflow of type $(u,\gmax,C)$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:below} is part (a) for a single source with constant inflow. Theorem~\ref{thm:sub} is part (b), and its second statement follows since the volume that has reached the sink is $u\theta-V(\theta)$.

\section{Fluid limits}\label{sec:fluid}

\begin{definition}\label{def:fluid}
Let $I$ be a compact interval. A \emph{fluid IDE} on $I$ with inflow bound $u$ consists of Lipschitz functions $A_e,D_e,q_e$ for $e\in E$ and $H_v$ for $v\ne t$ on $I$ such that:
\begin{enumerate}
\item[(F1)] $q_e\ge0$, and $q_e-A_e+D_e$ is constant on $I$;
\item[(F2)] $A_e$ and $D_e$ are non-decreasing, $D_e'\le\nu_e$ almost everywhere, and $D_e'=\nu_e$ almost everywhere on $\{\sigma:q_e(\sigma)>0\}$;
\item[(F3)] $\sum_{e\in\out(v)}A_e'=\sum_{e\in\inn(v)}D_e'+H_v'$ and $0\le H_v'\le u_v$ almost everywhere, for all $v\ne t$, and $A_e$ is constant for $e\in\out(t)$;
\item[(F4)] let $\lambda_v(\sigma)$ be the length of a shortest $v$-$t$ path with respect to the edge lengths $q_e(\sigma)/\nu_e$. If $e=vw$ and $\lambda_v(\sigma_0)<q_e(\sigma_0)/\nu_e+\lambda_w(\sigma_0)$, then $A_e$ is constant on a neighbourhood of $\sigma_0$ in $I$.
\end{enumerate}
\end{definition}

Here $A_e$ and $D_e$ count the arrivals at the queue of $e$ and the departures from it, and $H_v$ counts the inflow at $v$. The functions $\lambda_v$ are continuous, $\lambda_t=0$, and $\lambda_v\le q_e/\nu_e+\lambda_w$ for every edge $e=vw$.

\begin{lemma}[scaling limits]\label{lem:limit}
Let $f^n$ be IDE flows on the same network, with inflows of the same type $(u,\gmax,C)$. Let $b_n\ge0$, $M_n\to\infty$ and $I=[\alpha,\beta]$ with $b_n+M_n\alpha\ge0$ for all $n$, and suppose that $V^n(b_n+M_n\sigma)/M_n$ is bounded uniformly in $n$ and $\sigma\in I$. Then for a subsequence the functions $q^n_e(\sigma)=q_e(b_n+M_n\sigma)/M_n$, where $q_e$ is the queue in $f^n$, converge uniformly on $I$ to the queues $q_e$ of a fluid IDE with inflow bound $u$, and $V^n(b_n+M_n\sigma)/M_n$ converges uniformly to $\sum_eq_e(\sigma)$.
\end{lemma}

\begin{proof}
Write $\theta_n(\sigma)=b_n+M_n\sigma$. For the flow $f^n$ put
\begin{align*}
A^n_e(\sigma)&=\big(F^+_e(\theta_n(\sigma))-F^+_e(\theta_n(\alpha))\big)/M_n,\\
D^n_e(\sigma)&=\big(F^-_e(\theta_n(\sigma)+\tau_e)-F^-_e(\theta_n(\alpha)+\tau_e)\big)/M_n,
\end{align*}
and let $H^n_v(\sigma)$ be the inflow at $v$ during $[\theta_n(\alpha),\theta_n(\sigma)]$, divided by $M_n$. By~\eqref{eq:cap} we have $f_e^-\le\nu_e$, and by~\eqref{eq:cons} $f^+_e\le\rho:=\gmax+\sum_{e'}\nu_{e'}$ for edges that do not leave $t$, while $f_e^+=0$ for the others. So all functions $A^n_e$, $D^n_e$ and $H^n_v$ are $\rho$-Lipschitz and vanish at $\alpha$. By~\eqref{eq:queue}, $q^n_e=q^n_e(\alpha)+A^n_e-D^n_e$, and $q^n_e(\alpha)$ is bounded by assumption and~\eqref{eq:Vq}. By the theorem of Arzel\`a and Ascoli a subsequence of all these functions converges uniformly on $I$ to Lipschitz functions $A_e,D_e,H_v,q_e$. We pass to this subsequence.

Property (F1) holds for each $n$ and passes to the limit, and so does the monotonicity of $A_e$ and $D_e$ and the Lipschitz constant $\nu_e$ of $D_e$. Suppose $q_e(\sigma_0)>0$. By uniform convergence and continuity there is a neighbourhood $J$ of $\sigma_0$ on which $q^n_e>0$ for all large $n$. By~\eqref{eq:cap}, $D^n_e$ has slope $\nu_e$ on $J$, and so has $D_e$. This proves (F2).

For (F3), integrate~\eqref{eq:cons} over $[\theta_n(\alpha),\theta_n(\sigma)]$ and divide by $M_n$. The result is $\sum_{\out(v)}A^n_e(\sigma)=\sum_{\inn(v)}\widetilde D^n_e(\sigma)+H_v^n(\sigma)$, where $\widetilde D^n_e$ is defined as $D^n_e$ without the two shifts by $\tau_e$. Since $0\le F^-_e(\theta+\tau_e)-F_e^-(\theta)\le\nu_e\tau_e$, we have $|\widetilde D^n_e-D^n_e|\le\nu_e\tau_e/M_n$. So the integrated form of the first equation in (F3) holds in the limit, and differentiation gives (F3) almost everywhere. By~\eqref{eq:window}, $0\le H^n_v(\sigma)-H^n_v(\sigma')\le u_v(\sigma-\sigma')+C/M_n$ for $\sigma'\le\sigma$, hence $0\le H_v'\le u_v$.

For (F4), the rescaled label $\ell_v(\theta_n(\sigma))/M_n$ is the minimum of $\sum_{e\in P}(\tau_e/M_n+q^n_e(\sigma)/\nu_e)$ over the finitely many simple $v$-$t$ paths $P$. It converges to $\lambda_v(\sigma)$ uniformly on $I$. If the strict inequality in (F4) holds at $\sigma_0$, then by continuity and uniform convergence there is a neighbourhood $J$ of $\sigma_0$ such that for all large $n$ and all $\sigma\in J$ the edge $e$ is not active in $f^n$ at time $\theta_n(\sigma)$. By~\eqref{eq:ide}, $A^n_e$ is constant on $J$, and so is $A_e$.

The last statement follows from~\eqref{eq:Vq}.
\end{proof}

In a fluid IDE edges have no transit times, and there may be cycles of edges without queue, on which the rates $A_e'$ are not determined by the queues. The next lemma does not need to know these rates, because they cancel.

\begin{lemma}[drift]\label{lem:drift}
Consider a fluid IDE on $I$ with inflow bound $u$, and let $v=\sum_eq_e$ be its volume. For almost every $\sigma\in I$, with $Z=\{x\in N:\lambda_x(\sigma)=0\}$,
\begin{equation}\label{eq:drift}
v'(\sigma)=\sum_{x\in N\setminus Z}H_x'(\sigma)\ -\sum_{\substack{e=xy\\ q_e(\sigma)>0,\ y\in Z}}\nu_e .
\end{equation}
Consequently, for almost every $\sigma$ with $v(\sigma)>0$:
\begin{enumerate}
\item[(a)] under the strict cut condition $v'(\sigma)\le-\delta$, where $\delta=\min\{\gamma,\numin\}>0$ and $\numin=\min_e\nu_e$;
\item[(b)] under the weak cut condition $v'(\sigma)\le0$.
\end{enumerate}
\end{lemma}

\begin{proof}
We exclude the null set of those $\sigma$ at which one of the finitely many functions is not differentiable, or one of the almost-everywhere statements in (F2) and (F3) fails, or $q_e(\sigma)=0$ and $q_e'(\sigma)\ne0$ for some $e$. The last exception is empty for interior points of $I$, since $q_e\ge0$ has a minimum there. Fix any other $\sigma$ and write $a_e=A_e'(\sigma)$, $d_e=D_e'(\sigma)$, $h_x=H_x'(\sigma)$. For an edge $e=xy$ the following holds.
\begin{enumerate}
\item[(i)] If $q_e>0$, then $d_e=\nu_e$, by (F2).
\item[(ii)] If $q_e=0$, then $a_e=d_e$, by (F1) and $q_e'=0$.
\item[(iii)] If $x\in Z$, and $y\notin Z$ or $q_e>0$, then $a_e=0$. Indeed $\lambda_x=0<q_e/\nu_e+\lambda_y$, and (F4) applies.
\item[(iv)] If $x\notin Z$ and $y\in Z$, then $q_e>0$, since $0<\lambda_x\le q_e/\nu_e+\lambda_y=q_e/\nu_e$.
\end{enumerate}
Let $E_0$ be the set of edges $e=xy$ with $x,y\in Z$ and $q_e=0$, and $E_1$ the set of edges $e=xy$ with $y\in Z$ and $q_e>0$. By (iv), an edge with head in $Z$ lies in $E_0$ or in $E_1$.

We sum the equation in (F3) over all nodes of $Z\setminus\{t\}$. By (iii), only edges of $E_0$ contribute on the left. Edges of $E_0$ with tail $t$ have $a_e=0$ by (F3), so they may be added, and the left side equals $\sum_{e\in E_0}a_e=\sum_{e\in E_0}d_e$ by (ii). On the right we obtain the sum of $d_e$ over the edges of $E_0\cup E_1$ whose head is not $t$, plus $\sum_{x\in Z\setminus\{t\}}h_x$. The terms $d_e$ of the edges in $E_0$ with head different from $t$ cancel, and with (i)
\[
\sum_{e\in E_0,\ \text{head }t}d_e=\sum_{e\in E_1,\ \text{head}\ne t}\nu_e+\sum_{x\in Z\setminus\{t\}}h_x .
\]
Adding $\sum_{e\in E_1,\,\text{head }t}d_e=\sum_{e\in E_1,\,\text{head }t}\nu_e$ gives the rate into the sink,
\begin{equation}\label{eq:sink}
\sum_{e\in\inn(t)}d_e=\sum_{e\in E_1}\nu_e+\sum_{x\in Z\setminus\{t\}}h_x .
\end{equation}
Finally $v'=\sum_e(a_e-d_e)$ by (F1), and summing (F3) over all $x\ne t$ gives $\sum_ea_e=\sum_{e\notin\inn(t)}d_e+\sum_{x\ne t}h_x$. So $v'=\sum_{x\ne t}h_x-\sum_{e\in\inn(t)}d_e$, and~\eqref{eq:sink} yields~\eqref{eq:drift}.

For the consequences, suppose first that $u(N\setminus Z)>0$. By (iv) we have $\inn(Z)\subseteq E_1$, and $h_x\le u_x$. So $v'\le u(N\setminus Z)-\nu(\inn(Z))$, which is at most $-\gamma$ under the strict and at most $0$ under the weak cut condition. Suppose now that $u(N\setminus Z)=0$. Then $h_x=0$ for $x\notin Z$, and $v'=-\nu(E_1)\le0$. If $v(\sigma)>0$, then $E_1$ is not empty: among the edges with a positive queue choose $e=xy$ with $\lambda_y$ minimal. If $\lambda_y>0$, a shortest $y$-$t$ path contains an edge $x'y'$ with a positive queue, and $\lambda_{y'}<\lambda_{x'}\le\lambda_y$, which contradicts the choice. So $y\in Z$, $e\in E_1$ and $v'\le-\numin$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:general}(a)]
If $\gmax=0$, then $V=0$. Let $\gmax>0$ and suppose that no such constant exists. Then there are IDE flows $f^n$ with inflow of type $(u,\gmax,C)$ whose volumes satisfy $\sup_\theta V^n(\theta)>M_n$ with $M_n\to\infty$. Let $b_n$ be the first time with $V^n(b_n)=M_n$; it exists since $V^n$ is continuous and $V^n(0)=0$. The volume grows at rate at most $\gmax$, so $b_n\ge M_n/\gmax$. Let $I=[-a,0]$ with $a=1/(2\gmax)$. Then $b_n-M_na\ge0$, and for $\sigma\in I$
\[
1-\gmax|\sigma|\ \le\ V^n(b_n+M_n\sigma)/M_n\ \le\ 1 .
\]
By Lemma~\ref{lem:limit} a subsequence of these functions converges to the volume $v$ of a fluid IDE on $I$. So $v(0)=1$, and $\frac12\le v\le1$ on $I$. By Lemma~\ref{lem:drift}(a), $v'\le-\delta$ almost everywhere on $I$, and hence $v(-a)\ge1+\delta a>1$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:general}(b)]
Suppose the statement fails for some $\eps>0$. Then there are IDE flows $f^n$ with inflow of type $(u,\gmax,C)$ and times $\theta_n\to\infty$ with $V^n(\theta_n)>\eps\theta_n$. Apply Lemma~\ref{lem:limit} with $b_n=0$, $M_n=\theta_n$ and $I=[0,1]$; the assumption holds since $V^n(\theta)\le\gmax\theta$. The limit volume $v$ is Lipschitz with $v(0)=0$ and $v(1)\ge\eps$. Let $\sigma_0<1$ be the last zero of $v$ in $[0,1]$. Then $v>0$ on $(\sigma_0,1]$, and Lemma~\ref{lem:drift}(b) gives $v(1)=\int_{\sigma_0}^1v'\le0$, a contradiction.
\end{proof}

\section{Disjoint paths at the critical inflow}\label{sec:paths}

In this section we prove Theorem~\ref{thm:paths} in a form that is used again in Section~\ref{sec:comp}: the paths may end at different nodes, and the remaining distance from there may vary in time.

\paragraph{Setting.}
Let $\pi_1,\dots,\pi_m$ be internally disjoint paths from a node $s$. Path $\pi_i$ has the edges $e_{i1},\dots,e_{im_i}$ in this order, with transit times $\tau_{ik}>0$ and capacities $\nu_{ik}>0$, and ends at a node $w(i)\neq s$, where its flow leaves the system. Flow enters only at $s$, at a measurable rate $g$ with $0\le g\le\gmax$, and it is split among the first edges of the paths; $G(\theta)=\int_0^\theta g$. The system is empty at time $0$, and on all edges~\eqref{eq:queue} and~\eqref{eq:cap} hold. We write
\begin{gather*}
c_i=\min_k\nu_{ik},\qquad T_i=\sum_k\tau_{ik},\qquad P_i=\sum_k\nu_{ik}\tau_{ik},\\
\kappa=\sum_ic_i,\qquad \cmin=\min_ic_i,\qquad \numax=\max_{i,k}\nu_{ik},\qquad D=\max_iT_i,\qquad P=\sum_iP_i .
\end{gather*}
Let $x_i(\theta)$ be the inflow rate of $e_{i1}$ and $y_i(\theta)$ the outflow rate of the last edge of $\pi_i$. Let $\Psi_i(\theta)=\int_0^\theta(x_i-y_i)$ be the volume on $\pi_i$, $V=\sum_i\Psi_i$, and $W_i(\theta)=\sum_kq_{ik}(\theta)/\nu_{ik}$ the current waiting time on $\pi_i$. Let $\beta_i:[0,\infty)\to[0,\Lambda]$ be continuous functions. We call $L_i=T_i+W_i+\beta_i$ the \emph{route label} of $\pi_i$ and put $L=\min_iL_i$. The equilibrium condition is
\begin{equation}\label{eq:route}
x_i(\theta)>0\quad\Longrightarrow\quad L_i(\theta)=L(\theta)\qquad\text{for almost every }\theta\text{ and all }i .
\end{equation}

An inner node of a path has one outgoing edge. So for an IDE flow on a network of internally disjoint $s$-$t$ paths, all of this holds with $w(i)=t$ and $\beta_i=0$: then $L_i$ is the current length of $\pi_i$, $L=\ell_s$, and~\eqref{eq:route} is~\eqref{eq:ide}. The minimum $s$-$t$ cut capacity is $\kappa$, since the narrowest edges of the paths form a cut, and sending $c_i$ along $\pi_i$ is a flow of value $\kappa$.

\paragraph{The constant.}
For $C\ge0$ let
\begin{equation}\label{eq:K}
\begin{aligned}
K_0&=\max_i\big(\numax(m_i-1)T_i+P_i+\gmax T_i\big),\\
K_{h+1}&=\numax\Big(D+\Lambda+\frac{K_0+(m-1)K_h+C}{\cmin}\Big)+P\qquad(0\le h\le m-2),
\end{aligned}
\end{equation}
and
\begin{equation}\label{eq:B}
B=m\,K_{m-1}+C .
\end{equation}
Since $\numax\ge\cmin$, we have $K_{h+1}\ge K_h$ for $m\ge2$.

\begin{proposition}\label{prop:paths}
In the setting above let $G(b)-G(a)\le\kappa(b-a)+C$ for all $0\le a\le b$. Then $V(\theta)\le B$ for all $\theta\ge0$.
\end{proposition}

The proof needs three facts about single paths.

\begin{lemma}\label{lem:single}
For every $i$:
\begin{enumerate}
\item[(a)] $y_i\le c_i$ almost everywhere;
\item[(b)] $c_iW_i\le\Psi_i\le\numax W_i+P_i$ at all times.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $e_{ik}$ be an edge with $\nu_{ik}=c_i$. Its outflow rate is at most $c_i$. If $k<m_i$, this is the inflow rate of $e_{i,k+1}$, which is at most $c_i\le\nu_{i,k+1}$. So the queue of $e_{i,k+1}$ never grows from its initial value $0$, and by~\eqref{eq:cap} the outflow rate of this edge is its inflow rate, shifted by the transit time, and again at most $c_i$. Continue to the last edge.

(b) As in~\eqref{eq:Vq}, $\sum_kq_{ik}\le\Psi_i\le\sum_kq_{ik}+P_i$, and $c_i\,q_{ik}/\nu_{ik}\le q_{ik}\le\numax\,q_{ik}/\nu_{ik}$.
\end{proof}

We say that $\pi_i$ \emph{idles} at time $\theta$ if $y_i(\theta)<c_i$.

\begin{lemma}[an idle path holds little flow]\label{lem:idle}
For every $i$ and almost every $\theta$ at which $\pi_i$ idles, $\Psi_i(\theta)\le K_0$.
\end{lemma}

\begin{proof}
If $\theta<T_i$, then $\Psi_i(\theta)\le\int_0^\theta x_i\le\gmax T_i\le K_0$. Let $\theta\ge T_i$, and write $n=m_i$. Put $\theta_k=\theta-(\tau_{ik}+\dots+\tau_{in})$, so $\theta_1=\theta-T_i\ge0$. The outflow rate of $e_{in}$ at time $\theta=\theta_n+\tau_{in}$ is below $c_i\le\nu_{in}$. By~\eqref{eq:cap}, $q_{in}(\theta_n)=0$, and the inflow rate of $e_{in}$ at time $\theta_n$ is $y_i(\theta)$. This is the outflow rate of $e_{i,n-1}$ at time $\theta_n=\theta_{n-1}+\tau_{i,n-1}$, and it is below $c_i\le\nu_{i,n-1}$. So the argument can be repeated, and $q_{ik}(\theta_k)=0$ for all $k$. Conditions~\eqref{eq:cons} and~\eqref{eq:cap} hold almost everywhere, and we use them at finitely many fixed shifts of $\theta$, so the conclusion holds for almost every $\theta$ at which $\pi_i$ idles.

A queue decreases at rate at most $\nu_{ik}$. Hence
\[
q_{ik}(\theta_1)\le\nu_{ik}(\theta_k-\theta_1)=\nu_{ik}(\tau_{i1}+\dots+\tau_{i,k-1})\le\nu_{ik}T_i,
\]
and $q_{i1}(\theta_1)=0$. So $W_i(\theta_1)\le(n-1)T_i$. By Lemma~\ref{lem:single}(b), $\Psi_i(\theta_1)\le\numax(n-1)T_i+P_i$, and during $[\theta_1,\theta]$ the path receives at most $\gmax T_i$.
\end{proof}

For $b\ge0$ and each path let
\[
\theta_i=\inf\Big\{\theta\in[0,b]:\int_\theta^bx_i=0\Big\}
\]
be the last time before $b$ at which $\pi_i$ is fed. Then $x_i=0$ almost everywhere on $[\theta_i,b]$, and $\Psi_i$ is non-increasing there. If $\pi_i$ has received any flow before $b$, then $\theta_i>0$, and $x_i>0$ on a set of positive measure in $(\theta',\theta_i)$ for every $\theta'<\theta_i$. So by~\eqref{eq:route} there are times arbitrarily close to $\theta_i$ with $L_i=L$, and by continuity
\begin{equation}\label{eq:lastfed}
L_i(\theta_i)=L(\theta_i).
\end{equation}

\begin{lemma}[one small path bounds all]\label{lem:small}
Let $b\ge0$, $M\ge\max_{[0,b]}V$ and $C'\ge M-V(b)$, and let $\Psi_j(b)\le K_0$ for some $j$. Then $V(b)\le m\,K'_{m-1}$, where $K'_0=K_0$ and $K'_1,\dots,K'_{m-1}$ are defined as in~\eqref{eq:K} with $C'$ in place of $C$.
\end{lemma}

\begin{proof}
For $0\le h\le m-1$ let $S_h=\{i:\Psi_i(b)>K'_h\}$. These sets decrease in $h$, and $j\notin S_0$, so $|S_0|\le m-1$. We show that $S_{h+1}$ is a proper subset of $S_h$ if $S_h\ne\emptyset$ and $h\le m-2$. Then $S_{m-1}=\emptyset$, and the claim follows.

Let $S_h\neq\emptyset$ and $\tau=\max_{i\in S_h}\theta_i$, and let $i^*\in S_h$ be a path with $\theta_{i^*}=\tau$. This path is not empty at time $b$, so it was fed, and~\eqref{eq:lastfed} holds for it.

\emph{Step 1: $b-\tau$ is small.} A path $i\in S_h$ is not fed during $[\tau,b]$, so there $\Psi_i\ge\Psi_i(b)>K_h'\ge K_0$. By Lemma~\ref{lem:idle} and Lemma~\ref{lem:single}(a) it delivers flow at rate $y_i=c_i$ almost everywhere on $[\tau,b]$. Therefore
\[
\sum_{i\in S_h}\Psi_i(b)=\sum_{i\in S_h}\Psi_i(\tau)-(b-\tau)\sum_{i\in S_h}c_i\ \le\ M-\cmin(b-\tau).
\]
The other paths, at most $m-1$ in number, hold at most $K'_h$ each at time $b$. So $M-C'\le V(b)\le M-\cmin(b-\tau)+(m-1)K_h'$, that is,
\begin{equation}\label{eq:step1}
b-\tau\ \le\ \frac{(m-1)K'_h+C'}{\cmin}.
\end{equation}

\emph{Step 2: the path fed last is short.} Path $\pi_j$ delivers flow at rate at most $c_j$, so $\Psi_j(\tau)\le\Psi_j(b)+c_j(b-\tau)\le K_0+c_j(b-\tau)$. By Lemma~\ref{lem:single}(b), $W_j(\tau)\le\Psi_j(\tau)/c_j\le K_0/\cmin+b-\tau$. With~\eqref{eq:lastfed} and $\beta_{i^*}\ge0$,
\[
W_{i^*}(\tau)\ \le\ L_{i^*}(\tau)=L(\tau)\ \le\ L_j(\tau)\ \le\ D+\Lambda+\frac{K_0}{\cmin}+(b-\tau).
\]
By Lemma~\ref{lem:single}(b) and~\eqref{eq:step1},
\[
\Psi_{i^*}(b)\ \le\ \Psi_{i^*}(\tau)\ \le\ \numax W_{i^*}(\tau)+P\ \le\ \numax\Big(D+\Lambda+\frac{K_0+(m-1)K'_h+C'}{\cmin}\Big)+P\ =\ K'_{h+1}.
\]
So $i^*\notin S_{h+1}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:paths}]
Fix $\theta\ge0$, let $M=\max_{[0,\theta]}V$, and let $\theta_0\le\theta$ with $V(\theta_0)=M$. Let $Q$ be the set of times in $[0,\theta_0]$ at which some path idles. We have $V'=g-\sum_iy_i$ almost everywhere, and $\sum_iy_i=\kappa$ almost everywhere outside $Q$ by Lemma~\ref{lem:single}(a). If $Q$ is a null set, then $M=G(\theta_0)-\kappa\theta_0\le C\le B$.

Otherwise let $\theta^*$ be the essential supremum of $Q$, that is, the smallest number such that $Q\cap(\theta^*,\theta_0]$ is a null set. Then
\[
M-V(\theta^*)=G(\theta_0)-G(\theta^*)-\kappa(\theta_0-\theta^*)\le C .
\]
Let $\eps>0$. The set $Q\cap(\theta^*-\eps,\theta^*]$ has positive measure. So by Lemma~\ref{lem:idle} it contains a time $b$ such that for some $j$ the path $\pi_j$ idles at $b$ and $\Psi_j(b)\le K_0$. Since $|V'|\le\rho:=\max\{\gmax,\kappa\}$, we have $V(b)\ge V(\theta^*)-\rho\eps\ge M-C-\rho\eps$. We apply Lemma~\ref{lem:small} with $C'=C+\rho\eps$ and obtain
\[
V(\theta)\le M\le V(b)+C+\rho\eps\le m\,K'_{m-1}+C+\rho\eps .
\]
The number $K'_{m-1}$ depends continuously on $C'$. For $\eps\to0$ we get $V(\theta)\le m\,K_{m-1}+C=B$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:paths}]
The constant inflow $u\le\kappa$ satisfies the assumption of Proposition~\ref{prop:paths} with $C=0$ and $\gmax=u$, and $\Lambda=0$. If $u=\kappa$, then $V'=\sum_i(c_i-y_i)\ge0$ almost everywhere by Lemma~\ref{lem:single}(a), so $V$ is non-decreasing, and it is bounded.
\end{proof}

For two paths, \eqref{eq:B} reads $B=2\numax\big(D+\Lambda+(2K_0+C)/\cmin\big)+2P+C$. In general $K_{m-1}$ grows like $((m-1)\numax/\cmin)^{m-1}$, and we did not try to improve this dependence on $m$.

\section{Series compositions and fans}\label{sec:comp}

In this section a \emph{two-terminal network} $(H,a,b)$ is a network $H$ as in Section~\ref{sec:model} with a node $a$, the source, and sink $b\ne a$, such that no edge leaves $b$ and $b$ can be reached from every node. Flow enters only at $a$.

\begin{definition}\label{def:stable}
Let $r\ge0$. The network $(H,a,b)$ is \emph{stable at rate $r$} if for all $\gmax,C\ge0$ there is a constant that bounds the volume at all times in every IDE flow on $H$ whose inflow rate $g$ at $a$ satisfies $0\le g\le\gmax$ and
\begin{equation}\label{eq:win}
\int_x^yg\ \le\ r\,(y-x)+C\qquad\text{for all }0\le x\le y .
\end{equation}
\end{definition}

A network that is stable at rate $r$ is stable at every smaller rate.

\begin{definition}\label{def:class}
Let $\CC$ be the smallest class of pairs, consisting of a two-terminal network and a rate $r\ge0$, with the following properties.
\begin{enumerate}
\item[(C1)] If the minimum $a$-$b$ cut capacity of $H$ is larger than $r$, then $((H,a,b),r)\in\CC$.
\item[(C2)] (Series.) Let $(H_i,w_{i-1},w_i)$, $1\le i\le k$, be two-terminal networks such that $H_i$ and $H_{i+1}$ have exactly the node $w_i$ in common, and $H_i$ and $H_{i'}$ are disjoint for $|i-i'|\ge2$. If $((H_i,w_{i-1},w_i),r)\in\CC$ for all $i$, then $((\bigcup_iH_i,w_0,w_k),r)\in\CC$.
\item[(C3)] (Fans.) Let $\pi_1,\dots,\pi_m$ be internally disjoint paths from $a$, where $\pi_i$ ends at $w(i)\in\{w_1,\dots,w_k,b\}$ and has the narrowest capacity $c_i$. Every $w_j$ is the end of at least one path. Let $(R_j,w_j,b)$, $1\le j\le k$, be two-terminal networks that are disjoint except for $b$, do not contain $a$, and have no node in common with the paths other than the ends of the paths. Let $\kappa_j=\sum_{i:w(i)=w_j}c_i$. If $((R_j,w_j,b),\kappa_j)\in\CC$ for all $j$, and $r\le\sum_ic_i$, then the union of all $\pi_i$ and $R_j$, with source $a$ and sink $b$, belongs to $\CC$ at rate $r$.
\end{enumerate}
\end{definition}

Here $k=0$ is allowed in (C3); then all paths end at $b$, and we obtain the networks of internally disjoint paths with minimum cut at least $r$. By (C1) any network can be used as a part, with cycles, as long as its minimum cut is larger than the rate that it has to carry. For example, let two paths with narrowest capacity $1$ from $a$ merge at $w_1$ and continue through two parallel paths with narrowest capacity $1$ to $b$, and let a third path with narrowest capacity $1$ lead from $a$ directly to $b$. This network belongs to $\CC$ at rate $3$, which is its minimum cut capacity.

\begin{lemma}\label{lem:cut}
If $((H,a,b),r)\in\CC$, then the minimum $a$-$b$ cut capacity of $H$ is at least $r$.
\end{lemma}

\begin{proof}
By induction over the construction it suffices to find an $a$-$b$ flow of value $r$. In (C1) it exists by the max-flow min-cut theorem. In (C2) we concatenate flows of value $r$ in the $H_i$. In (C3) we send $c_i$ along every $\pi_i$ and continue with flows of value $\kappa_j$ in the $R_j$. This has value $\sum_ic_i\ge r$.
\end{proof}

We need to know that an IDE flow on a network is also an IDE flow on its parts.

\begin{lemma}[restriction]\label{lem:restrict}
Let $(G,a,b)$ be a two-terminal network and $(H,a',b')$ a two-terminal subnetwork such that every edge of $G$ that leaves a node of $H$ other than $b'$ belongs to $H$, every edge of $G$ that enters a node of $H$ other than $a'$ and $b'$ belongs to $H$, and $a\notin H$ or $a=a'$. Then for every IDE flow on $G$ the restriction to $H$ is an IDE flow on $(H,a',b')$, whose inflow at $a'$ is the rate at which flow arrives at $a'$ from the edges of $G$ outside $H$, plus the inflow of $G$ if $a=a'$. Moreover $\ell_x=\ell^H_x+\ell_{b'}$ for all nodes $x$ of $H$, where $\ell^H$ are the labels in $H$.
\end{lemma}

\begin{proof}
If $b\in H$, then $b=b'$, since a path from $b$ to $b'$ would otherwise start with an edge that leaves $b$. So a path in $G$ from a node $x$ of $H$ to $b$ visits $b'$, and up to its first visit it uses only edges of $H$. Hence its current length is at least $\ell^H_x+\ell_{b'}$. This value is attained by a shortest path in $H$ followed by a shortest $b'$-$b$ path. This proves the formula for the labels. So an edge $xy$ of $H$, for which $x\neq b'$, is active in $G$ if and only if it is active in $H$, and~\eqref{eq:ide} carries over. Conditions~\eqref{eq:queue} and~\eqref{eq:cap} concern single edges, and~\eqref{eq:cons} at a node $x\ne b'$ of $H$ involves only edges of $H$, except for the arrivals at $a'$ from outside.
\end{proof}

\begin{theorem}\label{thm:stable}
If $((H,a,b),r)\in\CC$, then $(H,a,b)$ is stable at rate $r$.
\end{theorem}

\begin{proof}
We use induction over the construction, and fix $\gmax,C\geq0$ and an IDE flow on $H$ as in Definition~\ref{def:stable}.

(C1) The strict cut condition holds for the single source $a$ with rate $r$, and the inflow is of type $(r,\gmax,C)$. So Theorem~\ref{thm:general}(a) applies.

(C2) Let $V_i$ be the volume in $H_i$. We show by induction on $i$ that $V_i\le B_i$ at all times for a constant $B_i$ that does not depend on the flow. Suppose this holds for all smaller indices, and put $S=\sum_{i'<i}B_{i'}$. In the union of the $H_{i'}$ edges that leave $w_i$ belong to $H_{i+1}$, and edges that enter an inner node of $H_i$ belong to $H_i$. So Lemma~\ref{lem:restrict} applies to $H_i$. Flow leaves $H_1\cup\dots\cup H_{i-1}$ only by arriving at $w_{i-1}$ on an edge of $H_{i-1}$, and it then enters $H_i$. Let $G(\theta)$ be the cumulative inflow at $w_0$ and $G_i(\theta)$ the volume that has arrived in this way by time $\theta$ (for $i=1$ let $G_1=G$). Then $G_i=G-\sum_{i'<i}V_{i'}$, and for $x\le y$
\[
G_i(y)-G_i(x)\ \le\ G(y)-G(x)+\sum_{i'<i}V_{i'}(x)\ \le\ r(y-x)+C+S .
\]
The rate $G_i'$ is at most the larger of $\gmax$ and the total capacity of the edges of $H_{i-1}$. Since $H_i$ is stable at rate $r$, the constant $B_i$ exists.

(C3) Lemma~\ref{lem:restrict} applies to each $R_j$. Its inflow at $w_j$ is the total rate at which the paths that end at $w_j$ deliver flow. By Lemma~\ref{lem:single}(a), whose proof uses only that each path starts empty, this rate is at most $\kappa_j$ at all times. So it satisfies~\eqref{eq:win} with rate $\kappa_j$ and $C=0$. Since $R_j$ is stable at rate $\kappa_j$, its volume is at most a constant $B_j$ at all times, and by~\eqref{eq:Vq} so is the sum of its queues. A simple $w_j$-$b$ path in $R_j$ has a current length of at most
\[
\Lambda_j=\sum_{e\in R_j}\tau_e+\frac{B_j}{\min_{e\in R_j}\nu_e},
\]
so $0\le\ell_{w_j}\le\Lambda_j$. Let $\Lambda=\max_j\Lambda_j$, or $\Lambda=0$ if $k=0$, and $\beta_i=\ell_{w(i)}$, where $\ell_b=0$. These functions are continuous with values in $[0,\Lambda]$. The flow on the paths is then in the setting of Section~\ref{sec:paths}: no edge enters $a$, all edges that leave $a$ are first edges of paths, and the first edge of $\pi_i$ is active if and only if $T_i+W_i+\beta_i=\ell_a=\min_{i'}(T_{i'}+W_{i'}+\beta_{i'})$. Since $r\le\sum_ic_i$, the inflow satisfies the assumption of Proposition~\ref{prop:paths}. So the volume on the paths is at most the constant~\eqref{eq:B} with this $\Lambda$, and the volume in $H$ is at most this constant plus $\sum_jB_j$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:comp}]
In a network with source $s$ and sink $t$, edges that leave $t$ carry no flow and may be deleted. If the network belongs to $\CC$ at rate $\kappa$, then it is stable at rate $\kappa$ by Theorem~\ref{thm:stable}, and the constant inflow $u=\kappa$ satisfies~\eqref{eq:win} with $r=\kappa$ and $C=0$.
\end{proof}

If a network is built with (C2) and (C3) only, the proof gives an explicit constant. The constants for the parts that enter by (C1) come from Theorem~\ref{thm:general} and are not explicit.

\section{Example: bounded queues without a steady state}\label{sec:example}

Consider the network in Figure~\ref{fig:example}(a), which is used in~\cite{gh}. It consists of the two paths $s,v,t$ and $s,w,x,t$. The edges $sv$ and $sw$ have capacity $2$, the others have capacity $1$, and all transit times are $1$. So $\kappa=2$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize,>=stealth,
  nd/.style={circle,draw,inner sep=0pt,minimum size=5.2mm},
  ax/.style={line width=0.5pt},
  qa/.style={line width=1pt,blue!70!black},
  qb/.style={line width=1pt,orange!85!black,densely dashed}]
\node[font=\small\bfseries] at (-0.35,3.35) {a};
\node[nd] (s) at (0,1.45) {$s$};
\node[nd] (v) at (1.5,2.55) {$v$};
\node[nd] (w) at (0.9,0.25) {$w$};
\node[nd] (x) at (2.3,0.25) {$x$};
\node[nd] (t) at (3.1,1.45) {$t$};
\draw[->,line width=1.3pt] (s) -- node[above left,inner sep=1.5pt] {$2$} (v);
\draw[->,line width=1.3pt] (s) -- node[below left,inner sep=1.5pt] {$2$} (w);
\draw[->,line width=0.6pt] (v) -- node[above right,inner sep=1.5pt] {$1$} (t);
\draw[->,line width=0.6pt] (w) -- node[below,inner sep=2.5pt] {$1$} (x);
\draw[->,line width=0.6pt] (x) -- node[below right,inner sep=1.5pt] {$1$} (t);
\begin{scope}[shift={(4.35,0.25)},x=0.3cm,y=0.85cm]
\node[font=\small\bfseries] at (-1.1,3.65) {b};
\node at (8,3.5) {$u=\frac32$};
\draw[ax] (0,3.1) -- (0,0) -- (16.3,0);
\foreach \i in {0,4,8,12,16} \draw[ax] (\i,0) -- (\i,-0.08) node[below] {$\i$};
\foreach \i in {0,1,2,3} \draw[ax] (0,\i) -- (-0.25,\i) node[left] {$\i$};
\node at (8,-0.75) {time $\theta$};
\draw[qa] (0,0) -- (1,0) -- (3,1) -- (4,1.5) -- (5.3333,0.1667) -- (8,1.5) -- (9.3333,0.1667) -- (12,1.5) -- (13.3333,0.1667) -- (16,1.5);
\draw[qb] (0,0) -- (4,0) -- (5.3333,0.6667) -- (6,0) -- (8,0) -- (9.3333,0.6667) -- (10,0) -- (12,0) -- (13.3333,0.6667) -- (14,0) -- (16,0);
\end{scope}
\begin{scope}[shift={(10.35,0.25)},x=0.3cm,y=0.85cm]
\node[font=\small\bfseries] at (-1.1,3.65) {c};
\node at (8,3.5) {$u=2=\kappa$};
\draw[ax] (0,3.1) -- (0,0) -- (16.3,0);
\foreach \i in {0,4,8,12,16} \draw[ax] (\i,0) -- (\i,-0.08) node[below] {$\i$};
\foreach \i in {0,1,2,3} \draw[ax] (0,\i) -- (-0.25,\i) node[left] {$\i$};
\node at (8,-0.75) {time $\theta$};
\draw[qa] (0,0) -- (1,0) -- (3,2) -- (4.5,0.5) -- (6.5,2.5) -- (8.25,0.75) -- (10.25,2.75) -- (12.125,0.875) -- (14.125,2.875) -- (16,1);
\draw[qb] (0,0) -- (3,0) -- (4.5,1.5) -- (6,0) -- (6.5,0) -- (8.25,1.75) -- (10,0) -- (10.25,0) -- (12.125,1.875) -- (14,0) -- (14.125,0) -- (16,1.875);
\end{scope}
\draw[qa] (6.2,-1.05) -- (6.9,-1.05) node[right,black] {$q_{vt}$};
\draw[qb] (8.9,-1.05) -- (9.6,-1.05) node[right,black] {$q_{wx}$};
\end{tikzpicture}
\caption{(a) The network, with the capacities at the edges; all transit times are $1$. (b) The two queues of an IDE flow with $u=3/2<\kappa$, which are periodic from time $3$ on. (c) The two queues of an IDE flow with $u=\kappa=2$. The other queues are zero in both flows.}
\label{fig:example}
\end{figure}

\begin{proposition}\label{prop:example}
For $u=3/2$ this network has an IDE flow whose queues and edge inflow rates are periodic with period $4$ from time $3$ on, where $q_{vt}$ takes all values between $1/6$ and $3/2$ in every period.
\end{proposition}

\begin{proof}
We have $\ell_v=1+q_{vt}$ and, as long as $q_{xt}=0$, $\ell_w=2+q_{wx}$. As long as $q_{sv}=q_{sw}=0$, the edge $sv$ is therefore active if and only if $q_{vt}\le1+q_{wx}$, and $sw$ if and only if $q_{vt}\ge1+q_{wx}$. Let the source send its inflow $3/2$ into $sv$ during $[0,3)$, then into $sw$ during $[3,\frac{13}3)$ and into $sv$ during $[\frac{13}3,7)$, and repeat the last two steps with period $4$. All other nodes have one outgoing edge. No queue forms on $sv$ and $sw$, as $3/2<2$.

The flow on $sv$ arrives at $v$ one time unit later. So $vt$ has inflow rate $3/2$ during $[1,4)$ and, in the first period, during $[\frac{16}3,8)$, and no inflow during $[4,\frac{16}3)$. Its queue grows at rate $1/2$ in the former intervals and decreases at rate $1$ in the latter. The edge $wx$ has inflow rate $3/2$ during $[4,\frac{16}3)$ and none during $[\frac{16}3,8)$. Its queue grows at rate $1/2$ and then decreases at rate $1$. This gives the following values, between which the queues are linear.
\begin{center}
\begin{tabular}{lcccccc}
\toprule
$\theta$ & $3$ & $4$ & $13/3$ & $16/3$ & $6$ & $7$\\
\midrule
$q_{vt}$ & $1$ & $3/2$ & $7/6$ & $1/6$ & $1/2$ & $1$\\
$q_{wx}$ & $0$ & $0$ & $1/6$ & $2/3$ & $0$ & $0$\\
$q_{vt}-1-q_{wx}$ & $0$ & $1/2$ & $0$ & $-3/2$ & $-1/2$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
The edge $wx$ delivers flow at rate $1$, so $xt$ has no queue. Before time $3$ we have $q_{vt}\le1$ and $q_{wx}=0$, so $sv$ is active. The last row shows that $sw$ is active during $[3,\frac{13}3]$ and $sv$ during $[\frac{13}3,7]$. At time $7$ the queues are the same as at time $3$, and so are the inflow rates during the last time unit on $sv$, $sw$ and $vt$; the edge $wx$ carries no flow at either time. So the pattern repeats with period $4$.
\end{proof}

A constant state satisfies the equilibrium conditions as well: if the flow on $s,v,t$ has rate $1$ with $q_{vt}=1$, and the flow on $s,w,x,t$ has rate $1/2$ without queues, then both paths have length $3$. The flow of Proposition~\ref{prop:example}, which starts in the empty network, does not approach it.

For $u=\kappa=2$ an exact computation gives the flow in Figure~\ref{fig:example}(c). Up to time $60$ its queues stay below $3$ and its volume stays below $8$, and both come close to these values, with maxima above $2.9999$ and $7.9998$. Theorem~\ref{thm:paths} applies to this network for all times. With $\numax=2$, $\cmin=1$, $D=3$, $P=7$ and $\gmax=2$ we obtain $K_0=22$, $K_1=101$ and $B=202$, so the constant is far from sharp here.

\section{Formal and numerical checks}\label{sec:lean}

\paragraph{Lean.}
The computation of the rate into the sink in Lemma~\ref{lem:drift} is formalized in Lean~4 (version 4.36.0-rc1) with Mathlib (revision \texttt{d875a8de}), in the file \texttt{lean/IdeDrift/Drift.lean} of the folder \texttt{laif/ide-bounded-queues} in \url{https://github.com/ssenge/LAIF}. The statements concern a finite network at a single time. Real numbers $a_e$, $d_e$, $\nu_e$, $h_v$, a set $Z$ that contains $t$, and a set of edges with a queue are given, and the hypotheses are flow conservation at all nodes other than $t$, no flow into edges that leave $t$, and the facts (i) to (iv) from the proof of Lemma~\ref{lem:drift}.
\begin{itemize}
\item \texttt{sink\_rate} proves equation~\eqref{eq:sink}.
\item \texttt{drift\_eq} proves that the total inflow minus the rate into the sink equals the right side of~\eqref{eq:drift}.
\item \texttt{drift\_le} proves that this number is at most $-\gamma$ if $\nu(\inn(Z))$ is at least the inflow outside $Z$ plus $\gamma$. With $\gamma=0$ this covers the weak cut condition.
\item \texttt{drift\_le\_nonvacuous} gives an instance with one edge and $\gamma=1/2$ in which all hypotheses of \texttt{drift\_le} hold.
\end{itemize}
The proofs use only the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Proved on paper only are the convergence to a fluid IDE (Lemma~\ref{lem:limit}), the derivation of the facts (i) to (iv), the bound $-\numin$ for the case without inflow outside $Z$, the conclusion of Theorem~\ref{thm:general}, and everything in Sections~\ref{sec:paths} to~\ref{sec:example}. The folder also contains a file \texttt{Tree.lean} with inequalities for networks of a different kind, which are not used here.

\paragraph{Numerical checks.}
IDE flows were computed exactly, in rational arithmetic, by an event-driven simulation that verifies the equilibrium conditions in every phase.
\begin{itemize}
\item The table in the proof of Proposition~\ref{prop:example} was recomputed from the rates alone, and all conditions of an IDE were verified up to time $40$.
\item On networks of two or three disjoint paths with inflow that switches on and off within the window bound ($36$ runs), the largest volume was at most $0.1$ times the constant~\eqref{eq:B}.
\item On $200$ random fans with $u=\kappa$, in which each group of paths is followed by one or two networks of disjoint paths, the volume on the paths and in every following network with minimum cut $\kappa_j$ stayed below the constant~\eqref{eq:B}, with the largest observed label in place of $\Lambda$. The largest ratio was $0.5$.
\item For Theorem~\ref{thm:below}, $347$ random networks with at most $7$ nodes, with and without cycles, were followed from the empty network with $u$ between $\frac12\kappa$ and $\frac{99}{100}\kappa$. In $345$ of them the largest queue during $(180,240]$ was at most $2\%$ above the largest queue before. The other two were followed up to time $1920$, and their largest queue during $(960,1920]$ was not larger than before.
\item For Lemma~\ref{lem:drift}, $100$ random networks with $u\le\frac9{10}\kappa$ were started with large random queues. The volume decreased at an average rate of at least $0.97\,\delta$. The lemma gives the rate $\delta$ in the limit of large volumes.
\end{itemize}
These computations cover finite times and small networks, and they illustrate the theorems without being part of the proofs.

\section{Limits and open questions}\label{sec:open}

The constant in Theorem~\ref{thm:below} is not explicit, and its growth as $u$ approaches $\kappa$ is not known. An explicit bound would need a version of Lemma~\ref{lem:drift} for finite volumes, with an error term for the transit times.

The main open case is the critical inflow $u=\kappa$ on general networks. By Lemma~\ref{lem:drift}, a fluid limit with $u=\kappa$ whose volume is positive and does not decrease has a minimum cut $\inn(Z)$ at almost every time, all of whose edges hold queues, and no other edge with a queue ends in $Z$. So unbounded volume, if it is possible, would have to come from effects of the order of the transit times, as in Figure~\ref{fig:example}(c), where the maxima of the queue $q_{vt}$ increase by smaller and smaller amounts. Simple networks outside the class $\CC$ at their critical rate arise when paths from the source branch again behind a shared edge that can hold a queue, for example an edge of capacity $5/2$ from $s$ to a node from which two paths with narrowest capacity $1$ lead to $t$, beside a third such path from $s$ to $t$, with $u=\kappa=3$. The argument of Section~\ref{sec:paths} treats the queues of different paths separately, and such networks are not covered by Theorem~\ref{thm:comp}. For some tree-like networks of this kind, bounded volume is proved with longer arguments in the folder named in Section~\ref{sec:lean}; they are not part of this paper.

For inflow below the minimum cut it is open how complicated the long-run behaviour of IDE flows can be. Proposition~\ref{prop:example} shows that a periodic flow is possible, although a steady state exists. The case of several sinks is outside the scope of this paper.

\section*{Use of AI}

The author chose the problems and is responsible for the content.


\begin{thebibliography}{9}
\bibitem{ghs} L.~Graf, T.~Harks, L.~Sering. Dynamic flows with adaptive route choice. Mathematical Programming. arXiv:1811.07381.
\bibitem{gh} L.~Graf, T.~Harks. A finite time combinatorial algorithm for instantaneous dynamic equilibrium flows. Mathematical Programming. arXiv:2007.07808.
\bibitem{cco} R.~Cominetti, J.~Correa, N.~Olver. Long term behavior of dynamic equilibria in fluid queuing networks. Operations Research, 2022. arXiv:2112.10412.
\end{thebibliography}
\end{document}